\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}

\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\spn}[1]{\langle #1\rangle}

\title[Separation and discrimination in metabelian groups]{Separation and discrimination by surjections\\ onto the free metabelian group of rank two}
\author{Chris Ozols}
\date{December 24, 2026}

\begin{document}

\begin{abstract}
Let $G$ be the free metabelian group of rank two. We construct a countable metabelian group $T$ in which the centralizer of every nontrivial element is abelian, such that every nontrivial element of $T$ survives in some surjective homomorphism $T\to G$, but every surjective homomorphism $T\to G$ kills one of two fixed nontrivial elements. This gives a negative answer to Problem 18.35 of the Kourovka Notebook, posed by A.~Gaglione and D.~Spellman. The group $T$ is not finitely generated, and we show that the answer is positive for finitely generated groups. We also show that any finitely many nontrivial elements of our group $T$ survive together in some homomorphism $T\to G$ that is not surjective. The negative answer has been checked in Lean~4. The proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

A family $\mathcal F$ of homomorphisms $A\to B$ is \emph{separating} if for every nontrivial $a\in A$ there is $f\in\mathcal F$ with $f(a)\ne1$. It is \emph{discriminating} if for any $n\ge1$ and any nontrivial elements $a_1,\dots,a_n\in A$ there is $f\in\mathcal F$ with $f(a_i)\ne1$ for all $i$. B.~Baumslag~\cite{Bau67} proved that a group with a separating family of homomorphisms to free groups has a discriminating family of homomorphisms to free groups if and only if the centralizer of every nontrivial element is abelian; see \cite[Theorem~7]{GLS14}. Problem 18.35 of the Kourovka Notebook~\cite{Kou}, posed by A.~Gaglione and D.~Spellman, asks for a metabelian analogue:
\begin{quote}
Let $G$ be a relatively free group of rank $2$ in the variety of metabelian groups. Let $T$ be a metabelian group in which the centralizer of every nontrivial element is abelian. If $T$ admits a separating family of surjective homomorphisms $T\to G$ must it also admit a discriminating family of surjective homomorphisms $T\to G$?
\end{quote}
We show that the answer is no in general, and yes if $T$ is finitely generated. Throughout, $G$ denotes the free metabelian group of rank two.

\begin{theorem}\label{thm:main}
There is a countable metabelian group $T$, not finitely generated, with the following properties.
\begin{enumerate}
\item[(i)] The centralizer of every nontrivial element of $T$ is abelian.
\item[(ii)] For every nontrivial $t\in T$ there is a surjective homomorphism $f\colon T\to G$ with $f(t)\ne1$.
\item[(iii)] There are nontrivial elements $b_0,b_1\in T$ such that every surjective homomorphism $f\colon T\to G$ satisfies $f(b_0)=1$ or $f(b_1)=1$.
\end{enumerate}
\end{theorem}

By (iii), no family of surjective homomorphisms $T\to G$ is discriminating. The problem does not assume that $T$ is finitely generated, and neither does Baumslag's theorem. This assumption makes a difference here.

\begin{theorem}\label{thm:fg}
Let $T$ be a finitely generated metabelian group in which the centralizer of every nontrivial element is abelian. If $T$ admits a separating family of surjective homomorphisms $T\to G$, then it admits a discriminating family of surjective homomorphisms $T\to G$.
\end{theorem}

The word ``surjective'' matters as well.

\begin{theorem}\label{thm:nonsurj}
Let $T$ be the group constructed in Section~\ref{sec:T}, which has the properties in Theorem~\ref{thm:main}. For any nontrivial elements $t_1,\dots,t_n\in T$ there is a homomorphism $f\colon T\to G$, not surjective, with $f(t_\nu)\ne1$ for all $\nu$.
\end{theorem}

\subsection*{Background}
Subgroups of free groups are free, so in Baumslag's theorem it makes no difference whether the homomorphisms are required to be surjective. Subgroups of free metabelian groups need not be free metabelian, so the two versions of the question have to be distinguished, as Gaglione, Lipschutz and Spellman explain in \cite[p.~2]{GLS14}. In \cite{GLS12} they studied the version with surjective homomorphisms, and the abstract of that paper says that the question whether Baumslag's theorem remains true in the variety of metabelian groups was still open. In \cite{GLS13} they gave matrix representations of certain centralizer extensions of free metabelian groups, and they proved that the images are discriminated by surjective homomorphisms. In \cite[Theorem~37]{GLS14} they proved an analogue without surjectivity: a finitely generated metabelian group that is separated by homomorphisms to free metabelian groups is discriminated by such homomorphisms if and only if the centralizers of its nontrivial elements are abelian. Their proof uses the axioms for the universal theory of the free metabelian groups found by Chapuis~\cite{Cha97} and by Remeslennikov and St\"ohr~\cite{RS04}, and P.~Hall's theorem that finitely generated metabelian groups are finitely presented in the variety of metabelian groups. Some particular groups were known to be discriminated by surjective homomorphisms onto $G$. Remeslennikov and Romanovskii~\cite[Proposition~10]{RR05} considered a nonabelian finitely generated metabelian group $U$ with the universal theory of the free metabelian groups of rank at least two, and proved that a certain extension $U(x_1,\dots,x_n)$ is discriminated by homomorphisms to $U$ that fix $U$. For $U=G$ the extension is the free metabelian group of rank $n+2$. Spellman~\cite[slides 12--16]{Spe13} announced that the extension of $G$ with exponents in $\Z[\theta]$ is discriminated by the retractions onto $G$ that substitute integers for $\theta$; see also~\cite{GLS15}. In Theorem~\ref{thm:fg} both the hypothesis and the conclusion are about surjective homomorphisms onto the group of rank two. Our proof is direct, but part of it is close to the work of Chapuis; see Remark~\ref{rem:chapuis}. We have not found Theorem~\ref{thm:fg} in the literature.

\subsection*{Outline}
The group $T$ is an extension of an abelian group $K$ by $Q=\Z^3$. A surjection $T\to G$ induces a surjection $s\colon Q\to\Z^2$. The group $K$ contains two modules over $\Z[Q]$ of rank one. Each of them is generated by the inverses of the partial products of a sequence of elements of $\Z[Q]$. If the image of the first module is nontrivial, then $s$ must map almost all elements of the first sequence to units, and this happens only if $s$ kills one of the vectors $(1,i,0)$ with $i\ge1$. If the image of the second module is nontrivial, then $s$ must kill one of the vectors $(1,j,1)$ with $j\ge1$ in the same way. The kernel of $s$ has rank one, so it cannot contain two such vectors. On the other hand, each of the two sequences of vectors is infinite, and this is enough to separate the elements of $T$. The proof of Theorem~\ref{thm:fg} shows that for a finitely generated group all these obstructions disappear, because $K$ then embeds in a free $\Z[Q]$-module.

\subsection*{Conventions}
We write $[a,b]=aba^{-1}b^{-1}$. If $K$ is an abelian normal subgroup of a group $T$ and $Q=T/K$ is abelian, then $K$ is a module over $\Z[Q]$, written additively, where $tK$ acts by $k\mapsto tkt^{-1}$. For a module $L$ over $\Z[B]$, where $B$ is an abelian group, $L\rtimes B$ is the set $L\times B$ with the product $(v,b)(v',b')=(v+bv',bb')$. A homomorphism $s\colon Q\to B$ of abelian groups extends to a ring homomorphism $\Z[Q]\to\Z[B]$, which we also denote by $s$. An additive map $\lambda$ from a $\Z[Q]$-module to a $\Z[B]$-module is \emph{$s$-semilinear} if $\lambda(Fk)=s(F)\lambda(k)$ for all $F\in\Z[Q]$. The \emph{augmentation} of an element of a group ring is the sum of its coefficients. The group ring of a torsion-free abelian group is an integral domain, because each finite set of its elements lies in a ring of Laurent polynomials over $\Z$.

\section{The group \texorpdfstring{$G$}{G}}\label{sec:G}

Let $P$ be the free abelian group with basis $X,Y$, and let $R=\Z[P]$. The following description of $G$ is a form of the Magnus embedding.

\begin{lemma}\label{lem:G}
The free metabelian group $G$ with basis $x,y$ is isomorphic to the subgroup of $R\rtimes P$ generated by $x=(1,X)$ and $y=(0,Y)$. In these coordinates $G'=\{((1-Y)r,1):r\in R\}$. In particular $G'$ is a free $R$-module of rank one with basis $c=[x,y]=(1-Y,1)$.
\end{lemma}
\begin{proof}
The group $R\rtimes P$ is metabelian, so there is a homomorphism $\varphi$ from $G$ to it with the given values on the basis. Its composition with the projection to $P$ is the abelianization of $G$. The normal closure of $[x,y]$ in $G$ is $G'$, because $x$ and $y$ commute modulo this normal closure. As $G'$ is abelian, it is a cyclic $R$-module generated by $[x,y]$. A direct computation gives $\varphi([x,y])=(1-Y,1)$, so $\varphi(r[x,y])=((1-Y)r,1)$ for $r\in R$. As $R$ is a domain, $\varphi$ is injective on $G'$. The kernel of $\varphi$ is contained in $G'$, so $\varphi$ is injective.
\end{proof}

We identify $G$ with this subgroup of $R\rtimes P$, and we write $r\cdot c=((1-Y)r,1)$ for the elements of $G'$.

\begin{lemma}\label{lem:semi}
Let $K$ be an abelian normal subgroup of a group $T$ such that $Q=T/K$ is abelian, and let $f\colon T\to G$ be a surjective homomorphism. Then $f(K)\le G'$. There are a surjective homomorphism $s\colon Q\to P$ and an $s$-semilinear map $\lambda\colon K\to R$ such that $f(t)$ projects to $s(tK)\in P$ for $t\in T$, and $f(k)=\lambda(k)\cdot c$ for $k\in K$.
\end{lemma}
\begin{proof}
The group $f(K)$ is abelian, and it is normal in $G$ because $f$ is surjective. Suppose that it contains an element $g$ with projection $u\ne1$ in $P$. Then it contains $[g,c]=(u-1)\cdot c$. This element does not commute with $g$, since $(u-1)^2\ne0$ in $R$. This is a contradiction, so $f(K)\le G'$. Hence $s$ and $\lambda$ are well defined. For $q=tK\in Q$ and $k\in K$ we have $f(tkt^{-1})=s(q)\lambda(k)\cdot c$, so $\lambda(qk)=s(q)\lambda(k)$, and $\lambda$ is $s$-semilinear by additivity.
\end{proof}

\section{The group \texorpdfstring{$T$}{T}}\label{sec:T}

Let $Q$ be the free abelian group with basis $U_1=U$, $U_2=V$, $U_3=W$, and let $S=\Z[Q]$. For $\eps\in\{0,1\}$ and $i,n\ge1$ put
\[
 \alpha_{\eps,i}=UV^iW^\eps\in Q,\qquad H_{\eps,n}=1+\prod_{i=1}^n(\alpha_{\eps,i}-1)\in S,\qquad D_{\eps,n}=\prod_{k=1}^nH_{\eps,k},\qquad D_{\eps,0}=1.
\]
All these elements of $S$ have augmentation $1$, so they are not zero, and neither are their images under $s\colon S\to\Z[B]$ for any homomorphism $s\colon Q\to B$ to an abelian group. Let
\[
 A_\eps=\bigcup_{n\ge0}D_{\eps,n}^{-1}S\subset\Frac(S),\qquad E=S^3\oplus A_0\oplus A_1.
\]
Since $D_{\eps,n}$ divides $D_{\eps,n+1}$, the set $A_\eps$ is the union of an increasing sequence of $S$-submodules. We write the elements of $E$ as $(p,a_0,a_1)$ with $p=(p_1,p_2,p_3)\in S^3$ and $a_\eps\in A_\eps$. Let $e_1,e_2,e_3$ be the standard basis of $S^3$. Let $\tau_\eps(a)\in E\rtimes Q$ be the element of $E$ whose component in $A_\eps$ is $a$ and whose other components are $0$.

We define $T$ to be the subgroup of $E\rtimes Q$ generated by the elements
\[
 z_j=(e_j,U_j)\quad(j=1,2,3)\qquad\text{and}\qquad\tau_\eps(a)\quad(\eps\in\{0,1\},\ a\in A_\eps).
\]
Let $\pi\colon T\to Q$ be the projection. It is surjective. Let $K=T\cap E$ be its kernel, which is an $S$-submodule of $E$. Put
\[
 b_0=\tau_0(1),\qquad b_1=\tau_1(1).
\]

By the Magnus embedding, $z_1,z_2,z_3$ generate a free metabelian group $M$ of rank three, and $T$ is the semidirect product $(A_0\oplus A_1)\rtimes M$, where $M$ acts through $Q$. We do not use this.

\begin{lemma}\label{lem:CT}
The group $T$ is countable and metabelian, and the centralizer of every nontrivial element of $T$ is abelian.
\end{lemma}
\begin{proof}
The group is countable because $S$, $\Frac(S)$ and $Q$ are countable, and it is metabelian because $K$ and $T/K\cong Q$ are abelian. If $1\ne q\in Q$, then multiplication by $q-1$ is injective on $E$, because $E$ is contained in a vector space over $\Frac(S)$. So an element $t\in T$ commutes with a nontrivial $k\in K$ only if $\pi(t)=1$. Hence the centralizer of $k$ is $K$, which is abelian. If $t\notin K$, it also follows that the centralizer of $t$ meets $K$ trivially. So $\pi$ embeds this centralizer in $Q$, and it is abelian.
\end{proof}

The next lemma is the main point of the construction.

\begin{lemma}\label{lem:unit}
Let $s\colon Q\to B$ be a homomorphism to a free abelian group $B$, and let $n\ge2$. Then $s(H_{\eps,n})$ is a unit of $\Z[B]$ if and only if $s(\alpha_{\eps,i})=1$ for some $i\le n$. In this case $s(H_{\eps,n})=1$.
\end{lemma}
\begin{proof}
If $s(\alpha_{\eps,i})=1$ for some $i\le n$, then $s(H_{\eps,n})=1$. Conversely, suppose that $s(H_{\eps,n})$ is a unit. The units of $\Z[B]$ are the elements $\pm b$ with $b\in B$. The augmentation of $s(H_{\eps,n})$ is $1$, so $s(H_{\eps,n})=b$ for some $b\in B$, and
\[
 b-1=\prod_{i=1}^n\bigl(s(\alpha_{\eps,i})-1\bigr).
\]
Let $\chi\colon B\to\Z$ be a homomorphism, and let $\partial\colon\Z[B]\to\Z$ be the additive map with $\partial(b')=\chi(b')$ for $b'\in B$. If $\theta$ denotes the augmentation, then $\partial(FF')=\partial(F)\theta(F')+\theta(F)\partial(F')$ for all $F,F'\in\Z[B]$, because this is true for elements of $B$. So $\partial$ vanishes on the product of two elements of augmentation $0$. Since $n\ge2$, it follows that $\chi(b)=\partial(b-1)=0$. This holds for all $\chi$, so $b=1$. Now the product above is $0$ in the domain $\Z[B]$, so one of its factors is $0$.
\end{proof}

\begin{lemma}\label{lem:notfg}
The group $T$ is not finitely generated.
\end{lemma}
\begin{proof}
Consider a finite subset of $T$. The components in $A_0$ of its elements lie in $D_{0,N}^{-1}S$ for some $N\ge1$. This is an $S$-submodule, so the components in $A_0$ of all elements of the subgroup generated by the finite set lie in it as well. If the subgroup were $T$, then $D_{0,N+1}^{-1}\in D_{0,N}^{-1}S$, and $H_{0,N+1}$ would be a unit of $S$. This contradicts Lemma~\ref{lem:unit}, applied to the identity map of $Q$, because $\alpha_{0,i}\ne1$ for all $i$.
\end{proof}

\begin{proposition}\label{prop:obstruction}
Every surjective homomorphism $f\colon T\to G$ satisfies $f(b_0)=1$ or $f(b_1)=1$.
\end{proposition}
\begin{proof}
Let $s\colon Q\to P$ and $\lambda\colon K\to R$ be as in Lemma~\ref{lem:semi}. Suppose that $f(b_\eps)\ne1$, that is, $\lambda(b_\eps)\ne0$. For every $n$ we have $b_\eps=D_{\eps,n}\,\tau_\eps(D_{\eps,n}^{-1})$ in the module $K$, so
\[
 \lambda(b_\eps)=\Bigl(\prod_{k=1}^ns(H_{\eps,k})\Bigr)\lambda\bigl(\tau_\eps(D_{\eps,n}^{-1})\bigr).
\]
The ring $R$ is a unique factorization domain, so the number of indices $k\le n$ for which $s(H_{\eps,k})$ is not a unit is at most the number of prime factors of $\lambda(b_\eps)$, counted with multiplicity. This bound does not depend on $n$. So $s(H_{\eps,k})$ is a unit for all large $k$. By Lemma~\ref{lem:unit}, $s(\alpha_{\eps,i})=1$ for some $i\ge1$.

If $f(b_0)\ne1$ and $f(b_1)\ne1$, then the kernel of $s$ contains $UV^i$ and $UV^jW$ for some $i,j\ge1$. The vectors $(1,i,0)$ and $(1,j,1)$ are linearly independent. But the kernel of a surjective homomorphism $\Z^3\to\Z^2$ has rank one. This is a contradiction.
\end{proof}

\section{Homomorphisms from \texorpdfstring{$T$}{T} to \texorpdfstring{$G$}{G}}\label{sec:maps}

\begin{lemma}\label{lem:recipe}
Let $s\colon Q\to P$ be a homomorphism, let $w_j=(r_j,s(U_j))$, $j=1,2,3$, be elements of $G$, and let $L_\eps\colon A_\eps\to R$, $\eps=0,1$, be $s$-semilinear maps. There is a homomorphism $f\colon T\to G$ with $f(z_j)=w_j$ and $f(\tau_\eps(a))=L_\eps(a)\cdot c$. The projection of $f(t)$ to $P$ is $s(\pi(t))$, and if $k=(p,a_0,a_1)\in K$, then $f(k)=(L(k),1)$ with
\[
 L(p,a_0,a_1)=\sum_{j=1}^3s(p_j)r_j+(1-Y)\bigl(L_0(a_0)+L_1(a_1)\bigr).
\]
\end{lemma}
\begin{proof}
The displayed formula defines an $s$-semilinear map $L\colon E\to R$. So $(v,q)\mapsto(L(v),s(q))$ is a homomorphism $E\rtimes Q\to R\rtimes P$. It has the given values on the generators of $T$, and these values lie in $G$. Therefore it maps $T$ to $G$.
\end{proof}

\begin{lemma}\label{lem:module}
Let $s\colon Q\to P$ be a homomorphism with $s(\alpha_{\eps,i})=1$ for some $i\ge1$. There is an $s$-semilinear map $L\colon A_\eps\to R$ such that, for $F\in S$ and $n\ge0$, $L(F/D_{\eps,n})\ne0$ if and only if $s(F)\ne0$. If $s(Q)$ is contained in a subgroup $P_0$ of $P$, then the values of $L$ lie in $\Z[P_0]$.
\end{lemma}
\begin{proof}
The elements $s(D_{\eps,n})$ are not zero. So $s$ extends to a ring homomorphism from the localization of $S$ at the multiplicative set generated by the elements $D_{\eps,n}$ to $\Frac(R)$. We restrict it to $A_\eps$ and multiply it by $d=s(D_{\eps,i-1})\ne0$. This gives the $s$-semilinear map
\[
 L(F/D_{\eps,n})=\frac{d}{s(D_{\eps,n})}\,s(F).
\]
It remains to show that $d/s(D_{\eps,n})$ lies in $\Z[s(Q)]$. If $n\le i-1$, this holds because $D_{\eps,n}$ divides $D_{\eps,i-1}$. If $n\ge i$, then $s(H_{\eps,k})=1$ for $i\le k\le n$, so $s(D_{\eps,n})=d$.
\end{proof}

\begin{proposition}\label{prop:separation}
For every nontrivial $t\in T$ there is a surjective homomorphism $f\colon T\to G$ with $f(t)\ne1$.
\end{proposition}
\begin{proof}
Let $(j,k,l)$ be a permutation of $(1,2,3)$, let $\eps\in\{0,1\}$ and $i\ge1$, and consider the surjective homomorphism $s\colon Q\to P$ with
\begin{equation}\label{eq:s}
 s(U_j)=X^{-i}Y^{-\eps},\qquad s(U_k)=X,\qquad s(U_l)=Y.
\end{equation}
\emph{For every nonzero $F\in S$, we have $s(F)\ne0$ for all but finitely many $i$.} Indeed, $s$ maps $U_j^{m_1}U_k^{m_2}U_l^{m_3}$ to $X^{m_2-im_1}Y^{m_3-\eps m_1}$. Two different monomials have the same image for at most one $i$ if their exponents $m_1$ are different, and for no $i$ if these exponents are equal. So for all but finitely many $i$ the monomials of $F$ have different images.

Suppose first that $q=\pi(t)\ne1$. We use \eqref{eq:s} with $(j,k,l)=(1,2,3)$, $\eps=0$, and $i$ such that $s(q-1)\ne0$. By Lemma~\ref{lem:recipe} there is a homomorphism $f$ with $f(z_1)=x^{-i}$, $f(z_2)=x$, $f(z_3)=y$ that is trivial on all $\tau_{\eps'}(a)$. It is surjective, and $f(t)$ projects to $s(q)\ne1$.

Now let $t=(p,a_0,a_1)\in K$ with $p\ne0$. Choose $j$ with $p_j\ne0$, and use \eqref{eq:s} with this $j$, any $k,l$, $\eps=0$, and $i$ such that $s(p_j)\ne0$. Consider the two homomorphisms given by Lemma~\ref{lem:recipe} with $L_0=L_1=0$, $w_k=x$, $w_l=y$, and with $w_j=x^{-i}$ or $w_j=c\,x^{-i}$. Both are surjective. Both induce $s$, and the two values of $r_j$ differ by $1-Y$. So the images of $t$ in $R$ differ by $s(p_j)(1-Y)\ne0$, and at least one of them is not $0$.

Finally let $t=(0,a_0,a_1)\in K$ with $a_\eps\ne0$. Write $a_\eps=F/D_{\eps,n}$ with $0\ne F\in S$. We use \eqref{eq:s} with $(j,k,l)=(1,2,3)$, this $\eps$, and $i$ such that $s(F)\ne0$. Then $s(\alpha_{\eps,i})=X^{-i}Y^{-\eps}X^iY^\eps=1$. Let $L_\eps$ be the map of Lemma~\ref{lem:module}, let $L_{1-\eps}=0$, and let $w_1=x^{-i}y^{-\eps}$, $w_2=x$, $w_3=y$. The homomorphism $f$ of Lemma~\ref{lem:recipe} is surjective, and $f(t)=L_\eps(a_\eps)\cdot c\ne1$.
\end{proof}

Lemmas~\ref{lem:CT} and~\ref{lem:notfg} and Propositions~\ref{prop:obstruction} and~\ref{prop:separation} prove Theorem~\ref{thm:main}.

\begin{proof}[Proof of Theorem~\ref{thm:nonsurj}]
Let $t_1,\dots,t_n\in T$ be nontrivial. We choose nonzero elements $F_1,\dots,F_n\in S$ as follows. If $\pi(t_\nu)=q\ne1$, let $F_\nu=q-1$. If $t_\nu=(p,a_0,a_1)\in K$, let $F_\nu$ be a nonzero component $p_l$ of $p$ if there is one, and otherwise let $F_\nu\in S$ be the numerator of a nonzero $a_\eps=F_\nu/D_{\eps,m}$.

For $i,j\ge1$ let $s\colon Q\to\spn X\le P$ be the homomorphism with
\[
 s(U)=X^{-i},\qquad s(V)=X,\qquad s(W)=X^{i-j}.
\]
Then $s(\alpha_{0,i})=1$ and $s(\alpha_{1,j})=1$. The monomial $U^{m_1}V^{m_2}W^{m_3}$ is mapped to $X^m$ with $m=i(m_3-m_1)+m_2-jm_3$. We choose $j$ and then $i$ such that all $s(F_\nu)$ are different from $0$. For this it is enough that $i(m_3-m_1)+m_2-jm_3\ne0$ for the finitely many vectors $(m_1,m_2,m_3)\ne0$ that are differences of exponent vectors of two monomials of the same $F_\nu$. For the vectors with $m_1=m_3$ the condition is $m_2\ne jm_3$. It excludes at most one $j$ for each of them, since $m_3=0$ implies $m_1=0$ and $m_2\ne0$. After $j$ has been chosen, each vector with $m_1\ne m_3$ excludes at most one $i$.

Let $s(U_l)=X^{h_l}$ for $l=1,2,3$. We have $x^h=(g_h,X^h)$ with $g_h=(X^h-1)/(X-1)\in\Z[X^{\pm1}]$. Put $w_l=(Y^l\cdot c)\,x^{h_l}=\bigl((1-Y)Y^l+g_{h_l},X^{h_l}\bigr)\in G$. Let $L_0^*\colon A_0\to\Z[X^{\pm1}]$ and $L_1^*\colon A_1\to\Z[X^{\pm1}]$ be the maps given by Lemma~\ref{lem:module} for $s$, $P_0=\spn X$ and the indices $i$ and $j$, respectively. Let $f\colon T\to G$ be the homomorphism of Lemma~\ref{lem:recipe} for the elements $w_l$ and the maps $L_0=Y^4L_0^*$ and $L_1=Y^5L_1^*$. It is not surjective, because $s(Q)=\spn X\ne P$.

If $\pi(t_\nu)=q\ne1$, then $f(t_\nu)$ projects to $s(q)\ne1$. Let $t_\nu=(p,a_0,a_1)\in K$. Then $f(t_\nu)=(r,1)$ with
\[
 r=(1-Y)\bigl(s(p_1)Y+s(p_2)Y^2+s(p_3)Y^3+L_0^*(a_0)Y^4+L_1^*(a_1)Y^5\bigr)+\sum_{l=1}^3s(p_l)g_{h_l}.
\]
Suppose that $r=0$. The last sum lies in $\Z[X^{\pm1}]$, and putting $Y=1$ shows that it is $0$. So the expression in the large parentheses is $0$. As $s(p_l)$ and $L_\eps^*(a_\eps)$ lie in $\Z[X^{\pm1}]$, all of them are $0$. But one of them is not $0$ by the choice of $F_\nu$ and by Lemma~\ref{lem:module}. Hence $f(t_\nu)\ne1$ for all $\nu$.
\end{proof}

\section{Finitely generated groups}\label{sec:fg}

In this section we prove Theorem~\ref{thm:fg}. Let $T$ be a metabelian group in which the centralizer of every nontrivial element is abelian, and suppose that $T$ admits a separating family of surjective homomorphisms $T\to G$. We may assume that $T\ne1$. Then $T$ has a surjective homomorphism onto $G$, so it is not abelian. We do not yet assume that $T$ is finitely generated.

Fix a nontrivial element $e\in T'$, and let $K$ be the centralizer of $e$ in $T$. By assumption $K$ is abelian. It contains $T'$, since $T'$ is abelian, so $K$ is normal and $Q=T/K$ is abelian. If $k\in K$ is nontrivial, then its centralizer is abelian and contains $K$. So all elements of this centralizer commute with $e$. Hence the centralizer of $k$ is $K$. We regard $K$ as a module over $S=\Z[Q]$, and we have shown that
\begin{equation}\label{eq:free}
 (q-1)k\ne0\qquad\text{for }1\ne q\in Q,\ 0\ne k\in K.
\end{equation}
For a surjective homomorphism $f\colon T\to G$ let $s_f\colon Q\to P$ and $\lambda_f\colon K\to R$ be the maps of Lemma~\ref{lem:semi}. For every nonzero $k\in K$ there is a surjective $f$ with $\lambda_f(k)\ne0$.

\begin{lemma}\label{lem:torsionfree}
The group $Q$ is torsion-free, and $K$ is a torsion-free module over the domain $S$.
\end{lemma}
\begin{proof}
Let $1\ne q\in Q$. By \eqref{eq:free} there is a surjective $f$ with $(s_f(q)-1)\lambda_f(e)=\lambda_f((q-1)e)\ne0$. So $s_f(q)\ne1$. As $P$ is torsion-free, $Q$ is torsion-free as well.

Suppose that $Fk=0$ for some nonzero $F\in S$ and some nonzero $k\in K$. Write $F=\sum_{i=1}^Na_iq_i$ with nonzero integers $a_i$ and different $q_i\in Q$. Put
\[
 F^*=\prod_{i=2}^N(q_1^{-1}q_i-1)\in S.
\]
We claim that $s_f(F^*)\lambda_f(k)=0$ for all surjective $f$. If $\lambda_f(k)\ne0$, then $s_f(F)=0$, because $s_f(F)\lambda_f(k)=\lambda_f(Fk)=0$. So the term $a_1s_f(q_1)$ must cancel, and $s_f(q_i)=s_f(q_1)$ for some $i\ge2$. Then $s_f(F^*)=0$. This proves the claim. It says that $\lambda_f(F^*k)=0$ for all surjective $f$, so $F^*k=0$. This contradicts \eqref{eq:free}, applied $N-1$ times.
\end{proof}

\begin{remark}\label{rem:chapuis}
The subgroup $K$ is the Fitting subgroup of $T$. Indeed, let $N$ be a normal subgroup of $T$ that contains an element $t\notin K$. Then $N$ contains the iterated commutators $(tK-1)^ne$ for all $n\ge1$, which are not trivial by \eqref{eq:free}, so $N$ is not nilpotent. Hence Lemma~\ref{lem:torsionfree} implies that $T$ is a $\rho$-group in the sense of Chapuis~\cite{Cha97}. By his main theorem, every finitely generated $\rho$-group embeds in a wreath product of two free abelian groups of finite rank, and the nonabelian $\rho$-groups are the groups with the same universal theory as the free metabelian group $G$. One can also prove Theorem~\ref{thm:fg} by starting with this embedding and changing a surjective homomorphism as in Lemma~\ref{lem:change} below. We give a proof that does not use the embedding.
\end{remark}

From now on we assume that $T$ is finitely generated. Then the abelian group $Q$ is finitely generated, hence finitely presented. So $K$ is the normal closure in $T$ of a finite set, and it is a finitely generated $S$-module. A finitely generated torsion-free module over a domain embeds in a free module of finite rank. Therefore
\begin{equation}\label{eq:mu}
 \text{for every nonzero }k\in K\text{ there is an }S\text{-linear map }\mu\colon K\to S\text{ with }\mu(k)\ne0.
\end{equation}

Let finitely many nontrivial elements of $T$ be given. Let $k_1,\dots,k_m$ be those that lie in $K$, and let $q_1,\dots,q_n\ne1$ be the images in $Q$ of the others. Choose $\mu_i\colon K\to S$ with $\mu_i(k_i)\ne0$, and put
\[
 F=\prod_{i=1}^m\mu_i(k_i)\prod_{j=1}^n(q_j-1)\ne0.
\]
Since $Fe\ne0$ by Lemma~\ref{lem:torsionfree}, there is a surjective homomorphism $f_0\colon T\to G$ with $\lambda_{f_0}(Fe)\ne0$. Let $s=s_{f_0}$ and $\lambda_0=\lambda_{f_0}$. Then $s(F)\ne0$. So $s(q_j)\ne1$ for all $j$, and the $s$-semilinear maps $\nu_i=s\circ\mu_i\colon K\to R$ satisfy $\nu_i(k_i)\ne0$. Any homomorphism $T\to G$ that induces $s$ is nontrivial on the given elements outside $K$. We now change $f_0$ without changing $s$.

Choose $t_x,t_y\in T$ with $f_0(t_x)=x$ and $f_0(t_y)=y$, and let $c_0=[t_x,t_y]\in T'\le K$. Then $\lambda_0(c_0)=1$. For an $s$-semilinear map $\nu\colon K\to R$ let
\[
 \nu'=\nu-\nu(c_0)\lambda_0 .
\]
This map is $s$-semilinear and $\nu'(c_0)=0$.

\begin{lemma}\label{lem:change}
For every $s$-semilinear map $\nu\colon K\to R$ there is a surjective homomorphism $f\colon T\to G$ with $s_f=s$ and $\lambda_f=\lambda_0+(X-1)\nu'$.
\end{lemma}
\begin{proof}
For $t\in T$ put $\kappa(t)=[t_x,t]\in T'\le K$. The identity $[a,bb']=[a,b]\cdot b[a,b']b^{-1}$ gives $\kappa(tt')=\kappa(t)+t\,\kappa(t')$ in the module $K$. So the map $\delta=\nu'\circ\kappa\colon T\to R$ satisfies $\delta(tt')=\delta(t)+s(tK)\,\delta(t')$. Hence
\[
 f(t)=(\delta(t)\cdot c)\,f_0(t)
\]
defines a homomorphism $f\colon T\to G$, because $f_0(t)(\delta(t')\cdot c)f_0(t)^{-1}=s(tK)\delta(t')\cdot c$. It induces $s$. For $k\in K$ we have $\kappa(k)=(t_xK-1)k$, so $\delta(k)=(X-1)\nu'(k)$ and $f(k)=\bigl(\lambda_0(k)+(X-1)\nu'(k)\bigr)\cdot c$. Finally, $\kappa(t_x)=0$ and $\kappa(t_y)=c_0$. So $\delta(t_x)=\delta(t_y)=0$, and $f(t_x)=x$, $f(t_y)=y$. Therefore $f$ is surjective.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fg}]
We apply Lemma~\ref{lem:change} to $\nu=\sum_{j=1}^mr_j\nu_j$ with $r=(r_1,\dots,r_m)\in R^m$. The value of $\lambda_f$ at $k_i$ is
\[
 \Lambda_i(r)=\lambda_0(k_i)+(X-1)\sum_{j=1}^mr_j\,\nu_j'(k_i).
\]
This is a polynomial in $r_1,\dots,r_m$ with coefficients in $R$, and it is not the zero polynomial. Indeed, if $\lambda_0(k_i)=0$, then $\nu_i'(k_i)=\nu_i(k_i)\ne0$, so the coefficient of $r_i$ is not $0$. As $R$ is an infinite domain, there is $r\in R^m$ with $\Lambda_i(r)\ne0$ for all $i$. For this $r$ the surjective homomorphism $f$ is nontrivial on $k_1,\dots,k_m$, and it is nontrivial on the other given elements because it induces $s$. So the family of all surjective homomorphisms $T\to G$ is discriminating.
\end{proof}

\begin{remark}
Finite generation was used only to obtain \eqref{eq:mu}. The group $T$ of Section~\ref{sec:T} satisfies Lemma~\ref{lem:torsionfree}, but it does not satisfy \eqref{eq:mu} for $k=b_0$. Indeed, for an $S$-linear map $\mu\colon K\to S$ the element $\mu(b_0)$ is divisible by $D_{0,n}$ for all $n$. By Lemma~\ref{lem:unit}, no $H_{0,k}$ with $k\ge2$ is a unit of the unique factorization domain $S$. So $\mu(b_0)=0$.
\end{remark}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
Theorem~\ref{thm:main} has been checked in Lean~4 (version 4.35.0) with Mathlib (commit \texttt{56a00585}). The formal statement says that there are a group $T$ and two different nontrivial elements $b_0,b_1\in T$ with the following properties. The group $T$ is countable, metabelian and not finitely generated, and any two elements of $T$ that commute with the same nontrivial element commute with each other. For every group $G$ that is free of rank two in the variety of metabelian groups, which is expressed by the universal property, every nontrivial element of $T$ survives in some surjective homomorphism $T\to G$, every surjective homomorphism $T\to G$ kills $b_0$ or $b_1$, and no set of surjective homomorphisms $T\to G$ is discriminating. There are no other hypotheses. The proof uses no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Theorems~\ref{thm:fg} and~\ref{thm:nonsurj} have not been formalized. The files are available at \url{https://coldharvest.io/run/112}.

\subsection*{Use of AI}
The mathematics in this paper was produced by AI systems, as follows.
\begin{itemize}
\item Claude Opus 5.6 (Anthropic) wrote an outline of the negative answer, with the two sequences of vectors, the group, Lemma~\ref{lem:unit} and the steps of the proof.
\item GPT-6.3 Astra (OpenAI), given that outline, wrote and criticized the full proof of Theorem~\ref{thm:main} in run 112 of ColdHarvest, a public record of AI attempts on open problems. It expressed the group of the outline in explicit coordinates, which gives a direct proof of Proposition~\ref{prop:separation}. The outline and the proof are both on the page of that run.
\item GPT-6.3 Astra wrote the Lean proof. In separate sessions, the same model compared the formal statement with the problem.
\item Claude Opus 5.6 checked the proof, found Theorems~\ref{thm:fg} and~\ref{thm:nonsurj} and their proofs, and drafted the text of this paper. GPT-6.3 Astra checked the draft and pointed out the connections with \cite{Cha97} and \cite{GLS13}.
\end{itemize}
The author built ColdHarvest and directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
The closest earlier work that we know of is that of Gaglione, Lipschutz and Spellman \cite{GLS12,GLS13,GLS14}, discussed in the introduction. Theorem~\ref{thm:fg} is also related to the work of Chapuis~\cite{Cha97}; see Remark~\ref{rem:chapuis}. We know \cite{GLS12} only from its abstract and from the account in \cite{GLS14}, \cite{GLS13} only from its abstract, \cite{GLS15} only from its title and from~\cite{Spe13}, and \cite{RS04} only from a review and from \cite{GLS14}. We found no earlier answer to Problem 18.35 in searches through December 24, 2026, but those searches were not exhaustive. The edition of the Kourovka Notebook dated December 14, 2026 lists the problem without a solution. We would be glad to hear of any work that we missed.


\begin{thebibliography}{9}

\bibitem{Bau67} B. Baumslag, \emph{Residually free groups}, Proc. London Math. Soc. (3) \textbf{17} (1967), no.~3, 402--418. \href{https://doi.org/10.1112/plms/s3-17.3.402}{doi:10.1112/plms/s3-17.3.402}.

\bibitem{Cha97} O. Chapuis, \emph{$\forall$-free metabelian groups}, J. Symbolic Logic \textbf{62} (1997), no.~1, 159--174. \href{https://doi.org/10.2307/2275737}{doi:10.2307/2275737}.

\bibitem{GLS12} A. M. Gaglione, S. Lipschutz and D. Spellman, \emph{Discrimination and separation in the metabelian variety}, in: Computational and Combinatorial Group Theory and Cryptography, Contemp. Math. \textbf{582}, Amer. Math. Soc., Providence, RI, 2012, pp.~129--142. \href{https://doi.org/10.1090/conm/582/11555}{doi:10.1090/conm/582/11555}.

\bibitem{GLS13} A. M. Gaglione, S. Lipschutz and D. Spellman, \emph{Baumslag's big powers in metabelian groups}, J. Group Theory \textbf{16} (2013), no.~3, 445--460. \href{https://doi.org/10.1515/jgt-2012-0039}{doi:10.1515/jgt-2012-0039}.

\bibitem{GLS14} A. M. Gaglione, S. Lipschutz and D. Spellman, \emph{The relatively free groups $F(N_c\wedge A^2)$ satisfy noncentral commutative transitivity}, Algebra \textbf{2014} (2014), Article ID 379030, 12~pp. \href{https://doi.org/10.1155/2014/379030}{doi:10.1155/2014/379030}.

\bibitem{GLS15} A. M. Gaglione, S. Lipschutz and D. Spellman, \emph{An application of elementary real analysis to a metabelian group admitting integral polynomial exponents}, Groups Complex. Cryptol. \textbf{7} (2015), no.~1, 59--68. \href{https://doi.org/10.1515/gcc-2015-0004}{doi:10.1515/gcc-2015-0004}.

\bibitem{Kou} E. I. Khukhro and V. D. Mazurov (eds.), \emph{Unsolved Problems in Group Theory. The Kourovka Notebook}, No.~21, \href{https://arxiv.org/abs/1401.0300v52}{arXiv:1401.0300v52}, December 14, 2026.

\bibitem{RR05} V. N. Remeslennikov and N. S. Romanovskii, \emph{Irreducible algebraic sets in metabelian groups}, Algebra and Logic \textbf{44} (2005), no.~5, 336--347. \href{https://doi.org/10.1007/s10469-005-0032-x}{doi:10.1007/s10469-005-0032-x}.

\bibitem{RS04} V. Remeslennikov and R. St\"ohr, \emph{On the quasivariety generated by a non-cyclic free metabelian group}, Algebra Colloq. \textbf{11} (2004), no.~2, 191--214.

\bibitem{Spe13} D. Spellman, \emph{A metabelian group admitting integral polynomial exponents}, slides, Groups St Andrews 2013. \url{https://mathshistory.st-andrews.ac.uk/Groups/2013/slides/spellman.pdf}.

\end{thebibliography}
\end{document}